\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Counting perfect rainbow matchings in one-factorizations},
  pdfauthor={Emma Vine},pdfsubject={Enumerative combinatorics},
  pdfkeywords={One-factorization, rainbow matching, complete graph, alternating cycle}}
\usepackage[capitalise,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\numberwithin{equation}{section}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Prob}{\mathbb P}
\DeclareMathOperator{\E}{\mathbb E}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\bOne}{\mathbf 1}
\newcommand{\ov}{\overline}

\newcommand{\ii}{\mathrm i}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\op}{\mathrm{op}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.1em #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\readout}{\mathcal E}
\newcommand{\bench}{R_0}
\newcommand{\Rnorm}{\mathcal R}
\newcommand{\orderr}[1]{\mathcal O_{#1}}
\allowdisplaybreaks[1]

\begin{document}
\title[Counting perfect rainbow matchings]{Counting perfect rainbow matchings in one-factorizations}
\author{Emma Vine}
\email{emma.vine000@gmail.com}
\date{December 30, 2026}
\begin{abstract}
Let the edges of $K_n$, where $n=2m$, be partitioned into $n-1$
perfect matchings. How many perfect matchings take at most one edge
from each part? Divide their number by the number of perfect matchings
and by the probability that $m$ independent uniform draws from the
$n-1$ parts are distinct. As $n$ tends to infinity, the ratio is
\[
 e^{-1/4}\left(1+\frac{-1/3+Q/n^3}{n}+O(n^{-2})\right),
\]
uniformly over all such partitions. Here $Q$ counts the four-cycles
alternating between two parts. Thus the partition first affects the
answer at relative order $1/n$. We also give a formula to any fixed
order in terms of configurations of bounded size. These results have
been formally verified in Lean.
\end{abstract}
\maketitle
\section{Introduction}

A round-robin tournament on $n=2m$ teams has $n-1$ rounds, each a
perfect matching. Fix the schedule. In how many ways can we select
$m$ games, all in different rounds, so that each team plays
in exactly one selected game? The question concerns the choices
\emph{within} any given schedule. For the enumeration of schedules
themselves see \cite{schedule}.

Write $V$ for the vertex set of $K_n$, $C$ for a set of $M=n-1$
colours and $\chi$ for a proper edge-colouring with palette $C$.
The colour classes form a one-factorization. A matching is
\emph{rainbow} if its edges have distinct colours. Let $R=R(\chi)$
count unordered perfect rainbow matchings. Woolbright and Fu
\cite[Theorem~1.1]{WF} proved that $R>0$ for $m\ge3$.
They attribute the existence question to Rosa.

Write $(a)_j=a(a-1)\cdots(a-j+1)$ and put
\[
 \bench=\frac{n!}{2^m m!}\frac{(M)_m}{M^m},
 \qquad \Rnorm=R/\bench .
\]
Here $\bench$ is the expected count if the edge colours are chosen
independently and uniformly. Let $Q=Q(\chi)$ be the sum,
over unordered pairs of colours, of the number of four-cycles in
the union of the two colour classes.

\begin{theorem}\label{thm:main}
Uniformly over the one-factorizations of $K_n$, as $n=2m\to\infty$,
\begin{equation}\label{eq:main}
 \Rnorm=e^{-1/4}\left(1+\frac{-1/3+Q/n^3}{n}+O(n^{-2})\right).
\end{equation}
\end{theorem}

The coefficient varies even at a fixed order. Every pair of colours
contributes at most $n/4$ cycles. When $V=\mathbb F_2^a$ and the
colour is the sum of the endpoints, each pair attains this bound.
Indeed the two translations generate orbits of size four.
In the usual cyclic schedule, on $\mathbb Z_M\cup\{\infty\}$, give
$i,j$ the colour $(i+j)/2$ and $\infty,i$ the colour $i$.
No alternating four-cycle avoids $\infty$, since equality of the
two pairs of opposite sums would give two equal vertices.
A cycle $\infty,i,k,j$ requires $2i=k+j$ and $2j=i+k$, so
$3(i-j)=0$ and $k$ is determined. Hence $Q=O(n)$ in this case.
At orders $2^a$ the binary schedule thus has
$1+1/(8n)+O(n^{-2})$ times as many choices as the cyclic one.

\subsection{Related results}
A general upper bound follows by fixing a palette of $m$ colours.
Form a triple system on these colours and the $2m$ vertices, with
one triple per edge of a chosen colour, including that colour.
It is $m$-regular with codegrees at most one. Apply Tang and Zhao
\cite[Theorem~4.1]{TZ} with $3m$ vertices, uniformity three,
$m$ edges in a matching and parameter $\rho=4/m$. Summing over
palettes gives
\[
 R\le \binom M m(m/e^2)^m\exp(O(\sqrt m)).
\]
By Stirling's formula $\bench\asymp\binom M m\sqrt m\,(m/e^2)^m$.
Lee \cite{Lee} studies the partition function of regular hypergraphs
at fixed positive activities. Here we need the coefficient at the
largest possible size.

Across a balanced cut the same question becomes one about
permutations with no repeated colour. The counting estimates of
Perarnau and Serra \cite[Theorem~3 of the preprint]{PS} require
at most $m/k$ occurrences of each colour with $k\ge12$.
On every such cut the average class has size $m^2/M>m/2$.
A recent proof proposal \cite{Ar}, submitted by Gabriel Arellano,
gives a candidate relative asymptotic for bipartite boards under
a feasibility condition. Its general formula, if valid, would imply the leading
equivalent here after averaging over balanced cuts. We give the
reduction in Appendix~\ref{sec:comparison}. The relative error
$o(1)$ in that proposal leaves the correction in \eqref{eq:main}
undetermined. Our proof is independent of it.

For a precedent for the dependence of a correction on small
configurations, Eberhard, Manners and Mrazovi\'c
\cite[Theorem~1.4 and Section~8]{EMM} obtained a correction involving
involutions in their count of complete mappings of a group.

\subsection{Outline}
We interpolate between independent colours and the given colouring.
The coefficient of degree $j$ is a signed sum on $j$ edges, times
a factor recording sampling without replacement. A bound on a circle
of radius greater than one lets us discard all degrees beyond an
arbitrarily small fixed fraction of $n$. The key to that bound is
the unused half of the colour coordinates.

In the remaining range we require a few specified vertices and
colours to be covered. Removing one edge gives closed recurrences.
Their first approximation leads to the differential equation
$B'(u)=-uB(u)/2$. At the next order, two different ways of pairing
four vertices leave the term $Q$. In \cref{sec:orders} we use the
same recurrences to get a formula to any fixed order.

\section{Interpolation and truncation}\label{sec:extraction}

An unordered pair $ab$ and a colour $c$ form a triple. We allow
all colour choices, with the signed weight
\begin{equation}\label{eq:t}
 t^c_{ab}=\frac1n\bOne_{a\ne b}
     \left(\bOne_{\chi(a,b)=c}-\frac1M\right).
\end{equation}
Set the weight to zero on the diagonal. A packing consists of
triples using distinct vertices and distinct colours. Let $b_j$ be
the sum of the products of the weights over unordered packings of
size $j$, with $b_0=1$. Put
\begin{equation}\label{eq:D}
 D_j=\prod_{i=0}^{j-1}\frac1{(1-(2i+1)/n)(1-i/M)},
 \qquad S(z)=\sum_{j=0}^m D_j b_j z^j.
\end{equation}

\begin{proposition}\label[proposition]{prop:circle}
We have $S(1)=\Rnorm$. For every fixed $r>1$, for all sufficiently
large even $n$ and every $\chi$,
\begin{equation}\label{eq:circle}
 \sup_{|z|\le5/4}|S(z)|\le 2r^m.
\end{equation}
Consequently for any fixed integer $d\ge16$, putting $L=\lfloor n/d\rfloor$,
\begin{equation}\label{eq:tail}
 \sum_{j=L+1}^m |D_j b_j|\le 20(9/10)^{L+1}
\end{equation}
for all sufficiently large $n$ depending only on $d$.
\end{proposition}

For the identity alone, take a uniform perfect matching, and sum
over distinct labels on its edges with weights $1/M+zn t^c_{ab}$.
Divide by $(M)_m/M^m$. At $z=1$ the only surviving labelling is
the actual colouring, if rainbow. In degree $j$, a prescribed
packing contributes the probability
$\prod_{i<j}(n-2i-1)^{-1}$ of seeing its edges, times
$n^j(M-j)_{m-j}M^{j-m}/((M)_m/M^m)$ and the product of its weights.
This gives exactly \eqref{eq:D}. We now represent the same
polynomial in a form that also gives the bound.

\subsection{Two alphabets}
Add one colour $s$ and put $\chi(i,i)=s$. The completed table has
bijective rows and columns. For $x,w$ in the two copies of $\C^n$
indexed by $V$ and $C\cup\{s\}$, write
\[
 X_i=\sqrt n\,x_i,\quad W_c=\sqrt n\,w_c,\quad
 \ell(v)=n^{-1/2}\sum_i v_i,\quad H(w)=M^{-1}\sum_{c\in C}W_c.
\]
Use the usual Euclidean norm. Define
\begin{align*}
 T(x,y,w)&=n^{-1/2}\sum_{a,b}x_a y_b w_{\chi(a,b)},\\
 F&=T(x,x,w),\qquad A=\ell(x)^2 H(w),\qquad G_z=A+z(F-A).
\end{align*}
Let $J=\prod_i X_i\prod_c W_c$, including $s$. For a polynomial
$U$ of degree $n$ in each block set
\[
 \readout(U)=
 \frac1{\pi^{2n}(n!)^2}
 \int_{\C^{2n}} U(x,w)\ov{J(x,w)}e^{-\norm x^2-\norm w^2}\dd x\dd w.
\]
Lebesgue measure is taken in real and imaginary coordinates.
By integration of monomials this extracts the coefficient of
$\prod_i x_i\prod_c w_c$ multiplied by $n^n/(n!)^2$.

\begin{lemma}\label[lemma]{lem:reading}
For every complex $z$,
\[
 S(z)=2(M/n)^m\,\readout\big(G_z^m\ell(w)^m\big).
\]
\end{lemma}

\begin{proof}
In one block, $k$ distinct normalized letters completed by
$\ell^{n-k}$ give the factor $W(n,k)=n^k/(n)_k$. Indeed the
remaining letters can be placed in $(n-k)!$ orders. Any repetition
gives zero. In particular every diagonal term of $F-A$ disappears.

Choose $j$ factors $F-A$. In the colour block we now have $j$
specified real colours, $H^{m-j}$ and $\ell^m$. Exactly one
occurrence of $W_s/n$ must be taken in
$\ell^m=(W_s/n+(M/n)H)^m$. For distinct specified colours the
factor is therefore
\[
 \frac mn\left(\frac Mn\right)^{m-1}
 \left(\frac nM\right)^{n-j-1}W(n,j+1)
 =\frac mn\left(\frac nM\right)^{m-j}W(n,j+1).
\]
With $2(M/n)^m$ this becomes $W(M,j)$. The vertex block gives
$W(n,2j)$. For $a\ne b$ and $c\in C$ the coefficient of
$X_aX_bW_c$ in $F-A$ is $2t^c_{ab}/n$, counting both orientations.
Thus the coefficient of $z^j$ on the right is
\[
 \binom mj j!(2/n)^j W(n,2j) W(M,j)b_j=D_j b_j,
\]
by cancelling the even factors of $(n)_{2j}$. This includes $j=0,m$.
\end{proof}

\subsection{The gain from the unused colours}
Write $y=(x,w)$ and set $P_z(y)=4G_z\ell(w)$. For $|z|\le5/4$,
\begin{equation}\label{eq:sphere}
 |P_z(y)|\le (1+12/\sqrt n)\norm y^4.
\end{equation}
To see this, in any one of the three positions of $T$, contraction
against a vector gives a matrix of Hilbert--Schmidt norm equal to
the norm of that vector. Indeed the coordinate slices are permutation
matrices divided by $\sqrt n$, with disjoint supports. In particular
$|T(x,x,w)|\le\norm x^2\norm w$.

Let $e$ be the constant unit vector. Since $T(x,x,e)=\ell(x)^2$,
replacing $H$ by $\ell$ changes $G_z$ into $T(x,x,w_z)$ with
$w_z=\ell(w)e+z(w-\ell(w)e)$. As $|z|^2\le2$,
\[
 \norm{w_z}^2\le 2\norm w^2-|\ell(w)|^2,
 \qquad \norm{w_z}|\ell(w)|\le \norm w^2.
\]
It is the extra $\ell(w)$ in $P_z$ that absorbs the dilation.
Now $4\norm x^2\norm w^2\le\norm y^4$, and restoring $H$ costs
at most $12\norm y^4/\sqrt n$, since $|1-z|\le3$ and
$|H(w)-\ell(w)|\le4\norm w/\sqrt n$. This proves \eqref{eq:sphere}.

We also need a bound on variation in certain directions. Form
the block diagonal matrix
\[
 \mathcal M(y)=T(x,\cdot,\cdot)\oplus T(\cdot,\cdot,w).
\]
For the coordinate vectors $e_i$ in the sum of the two spaces,
write $B_i=\mathcal M(e_i)$. The slice description gives
\begin{equation}\label{eq:slices}
 \norm{\mathcal M(y)}_{\HS}=\norm y,\qquad
 \sum_i B_i^* B_i=\sum_i B_i B_i^*=I .
\end{equation}
For $\norm y,\norm{y'}\le R_*$ we claim
\begin{equation}\label{eq:transport}
 |P_z(y)-P_z(y')|\le 224\norm{\mathcal M(y-y')}_{\op} R_*^3.
\end{equation}
For $F$, change one argument at a time, using symmetry for the
second occurrence of $x$. The linear factors are controlled too,
since $\ell(x)=T(x,e,e)$, $\ell(w)=T(e,e,w)$ and, for any vertex
coordinate vector $e_a$,
\[
 H(w)=(n/M)(\ell(w)-T(e_a,e_a,w)).
\]
Thus $H$ costs at most a factor four, both for its value and for
its variation. Changing the four arguments of $4zF\ell(w)$ and
of $4(1-z)A\ell(w)$ gives $4(2\cdot4+3\cdot16)=224$.

\begin{proof}[Conclusion of \cref{prop:circle}]
Take $r>1$ and fix $0<\delta<1-r^{-1/4}$. Set $N=2n=4m$,
$U=P_z/r$ and $J_*=2^n J$. By \eqref{eq:sphere}, for $n$ sufficiently
large, $|U(y)|\le ((1-\delta)\norm y)^4$.
The arithmetic--geometric mean inequality gives
$|J_*(y)|\le\norm y^N$. By \eqref{eq:slices} and
\eqref{eq:transport}, \cref{lem:deform} in Appendix~\ref{sec:contour}
bounds the Gaussian integral of $U^m\ov{J_*}$, with denominator
$\pi^N N!$, by one in modulus. Passing to the two blocks gives
\[
 |\readout(G_z^m\ell(w)^m)|
 \le r^m \frac{(2n)!}{4^m2^n(n!)^2}\le r^m.
\]
This and \cref{lem:reading} give \eqref{eq:circle}.
For fixed $d$ choose $r>1$ with $r^d\le9/8$.
Cauchy's estimate gives $|D_jb_j|\le2r^m(4/5)^j$.
For $j>n/d$ we have $m<dj$, giving $2(9/10)^j$ as an upper bound.
Summing proves \eqref{eq:tail}.
\end{proof}

\section{Requiring vertices and colours}\label{sec:recurrences}

For $S\subseteq V$ let $X_j(S)$ be the sum defining $b_j$ restricted
to packings covering $S$. Let $Y_j^c(S)$ impose the further requirement
that the colour $c$ is used. Here and below colours are in $C$.
These sums replace the polynomial variables of the previous section.
Set all sums with negative subscript to zero. At $j=0$ only
$X_0(\varnothing)=b_0=1$ is nonzero.

Write $S+u$ and $S-u$ for adjoining and deleting a vertex.
On functions on subsets of $V$ put
\[
 (L_u f)(S)=
 \begin{cases}
 -f(S+u),&u\notin S,\\
 f(S-u)-2f(S),&u\in S .
 \end{cases}
\]
Operators at distinct vertices commute. The two useful properties of
\eqref{eq:t} are that every line sums to zero and that its absolute
sum is at most $2/n$, whichever index varies. Throughout, sums over
two vertex indices run over ordered pairs unless indicated otherwise.

\begin{lemma}\label[lemma]{lem:rec}
For $j\ge0$ and $x\notin S$,
\begin{align}
 Y_{j+1}^c(S)&=\frac12\sum_{u,v}t^c_{uv}
       L_u L_v(X_j-Y_j^c)(S),\label{eq:Y}\\
 X_{j+1}(S+x)&=\sum_{y,c} t^c_{xy}
   \big[(L_yY_j^c)(S+x)-(L_yY_j^c)(S)\big],\label{eq:X}\\
 (j+1)b_{j+1}&=-\frac12\sum_{a,b,c} t^c_{ab}Y_j^c(\{a,b\}).
 \label{eq:base}
\end{align}
\end{lemma}

\begin{proof}
Remove the unique triple of colour $c$. The remaining packing avoids
$c$, accounting for $X_j-Y_j^c$. If $u$ belongs to the removed
triple, the remaining packing must cover $S-u$ and avoid $u$.
This operation is $f(S-u)-f(S+u)=((I+L_u)f)(S)$.
Apply it to both endpoints. Every summand using $I$ in either place
vanishes on summing a line. Dividing by two gives \eqref{eq:Y}.

Instead remove the triple covering $x$. Its orientation is fixed.
For the remaining packing use
\[
 ((I+L_y)(X_j-Y_j^c))(S)-((I+L_y)(X_j-Y_j^c))(S+x).
\]
The terms in $X_j$ vanish on summing in $c$, and those using $I$
vanish on summing in $y$. This proves \eqref{eq:X}.
Finally sum \eqref{eq:Y} over $c$ at $S=\varnothing$.
The $X_j$ term cancels, and each packing on the left has $j+1$
colours.
\end{proof}

\subsection{The initial coefficients}
As a check on the signs and the factor of two, \eqref{eq:base}
at $j=0$ gives $b_1=0$. Covering $a,b$ and $c$ with one triple
forces that triple, so $Y_1^c(\{a,b\})=t^c_{ab}$ for $a\ne b$.
At $j=1$ the same recurrence therefore gives
\[
 2b_2=-\tfrac12\sum_{a,b,c}(t^c_{ab})^2
     =-\frac{n-2}{2n}.
\]
Indeed each of the $n(n-1)$ ordered pairs of distinct vertices
contributes $(1-1/M)/n^2$. For $n=4$ we get $D_2=8$ and
$S(z)=1-z^2$. Thus $S(1)=0$, as it should be since any two
disjoint edges of $K_4$ have the same colour. The issue at large
orders is to keep the gain from such cancellations as more vertices
are prescribed.

\subsection{Uniform bounds}
Call $k$ the number of requirements, so $k=|S|$ for $X_j(S)$
and $k=|S|+1$ for $Y_j^c(S)$. Let $Z_j$ denote either sum.
The following estimate makes the recurrences useful at large $j$.

\begin{lemma}\label[lemma]{lem:bound}
Fix $q=1/16$ and an integer $H\ge3$. There are constants
$A,B\ge1$, $0<p<1$ and $\alpha>0$, depending only on $H$, such
that for $n\ge A$ and $2j+\max(1,k)\le\alpha n$,
\begin{equation}\label{eq:bound}
 |Z_j|\le B q^j p^k (A/n)^{g(k)},\qquad
 g(k)=\min(H,\lceil k/3\rceil).
\end{equation}
\end{lemma}

\begin{proof}
For $k\ge1$ use \eqref{eq:Y} or \eqref{eq:X} to reduce $j+1$
to $j$. For $X$ choose one required vertex $x$. In \eqref{eq:Y}
call the step a hit if $u$ or $v$ is in $S$, and in \eqref{eq:X}
if $y\in S$. The total absolute coefficients, after expanding the
operators, satisfy
\[
\begin{array}{c|c|c}
 &\text{new number of requirements}&\text{absolute sum}\\ \hline
 \text{no hit}& k+1,\ k+2 &\le4\\
 \text{hit}& \max(0,k-3),\ldots,k+2&\le40k/n .
\end{array}
\]
Indeed, without a hit a new vertex gives just one term, requiring
that vertex. In \eqref{eq:Y} a hit restricts the pair to at most
$2k$ lines, each of mass at most $2/n$, and each operator has
absolute coefficient sum at most three. The factor $1/2$ cancels the cost of the two functions
$X_j$ and $Y_j^c$. In \eqref{eq:X} only $y$ can hit a remaining
requirement, and the added colour is always new. Terms with
$y=x$ or $u=v$ have zero weight.

Choose $p$ small, then $A$ large, then $\alpha$ small so that
\[
 4p\le q/2,\qquad 40(3H+2)p^{-3}/A\le q/2,\qquad
 40\alpha p^{-3}\le q/2 .
\]
Divide by the weight $p^k(A/n)^{g(k)}$. A step without a hit costs
at most $4p$. A hit costs at most $40kp^{-3}/A$ if $k\le3H+2$,
since the exponent drops by at most one. For $k\ge3H+3$ it cannot
drop and the cost is at most $40\alpha p^{-3}$.
This gives the factor $q$. The upper bound $k+2$ preserves the
range of the induction.

When $k=0$ use \eqref{eq:base}. Here $2(j+1)+1=2j+3$,
so the estimate is available for the three requirements on the
right. Since $\frac12\sum_{a,b,c}|t^c_{ab}|\le n$, the cost
is at most $Ap^3/(j+1)$. Choose an integer $J\ge\max(1,Ap^3/q)$
and in the induction use $J^{\min(j,J)}$ in place of $B$ at level $j$.
The extra factor $J$ suffices for $j<J$ and the denominator suffices
thereafter. The initial values satisfy the estimate. This proves
\eqref{eq:bound} with $B=J^J$.
\end{proof}

\section{The four-cycle term}\label{sec:local}

Set $\gamma=Q/n^3$. We have $0\le\gamma\le1/8$ by counting pairs
of colours. Apply \cref{lem:bound} with $H=3$, and fix an integer
$d\ge\max(16,4/\alpha)$. For $0\le j\le L=\lfloor n/d\rfloor$
write $\orderr r$ for $O(q^j n^{-r})$, uniformly in the indicated
vertices, colours and factorization. A bounded shift in $j$ only
changes the constant. We will prove the following recurrence.

\begin{proposition}\label[proposition]{prop:local}
For $n$ sufficiently large and $0\le j\le L$,
\begin{equation}\label{eq:local}
 (j+1)b_{j+1}=
 \left(-\frac12+\frac1n\right)b_{j-1}+
 \frac2n b_{j-2}+\frac{-5/2+4\gamma}{n} b_{j-3}+\orderr2 .
\end{equation}
\end{proposition}

We give the calculation, keeping the contribution of the repeated
pair separate from that of the cycles. In arguments of $X,Y$ we
write a string of distinct letters for the set of those vertices.
Define
\begin{align}
 S_V&=\sum_{y,c}(t^c_{xy})^2=\frac{n-2}{n^2},\qquad
 S_C=\frac12\sum_{u,v}(t^c_{uv})^2=\frac{n-2}{2nM},\label{eq:norms}\\
 K_{ab,uv}&=\sum_c t^c_{ab}t^c_{uv}
 =\frac{\bOne_{a\ne b,\,u\ne v}}{n^2}
 \left(\bOne_{\chi(a,b)=\chi(u,v)}-\frac1M\right).
 \label{eq:K}
\end{align}
These identities follow by summing \eqref{eq:t} on lines. In a line
with one vertex and the colour fixed, the exceptional entry occurs
at the other endpoint of the corresponding edge. For distinct
$x,y$ the exceptional positions are distinct. Thus
\begin{equation}\label{eq:overlap}
 \sum_z |t^c_{xz}t^c_{yz}|\le
 \frac{2}{n^2M}+\frac{n}{n^2M^2}=O(n^{-3}).
\end{equation}
In general the absolute sum of $t$ with one index fixed is $O(1)$,
and with two indices fixed it is $O(1/n)$.

\subsection{Up to three requirements}
For bounded $s=|S|$, the following are lower bounds on the number
of requirements on the right after expanding the operators.
The entries in the second row refer to removing a vertex of $S$.
\[
\begin{array}{c|ccc}
 &\text{no hit}&\text{one vertex hit}&\text{two vertices hit}\\ \hline
 Y_j^c(S)&s+2&s&s-2\\
 X_j(S),\ s>0&s+1&s-1&\text{---}
\end{array}
\]
The cost is $O(1)$ in the first column and $O(1/n)$ in each of
the other two. In particular \eqref{eq:bound} gives
\begin{equation}\label{eq:improved}
 X_j(abc)=\orderr2,\qquad
 X_j(abcdef)=\orderr3,\qquad Y_j^c(abcde)=\orderr3 .
\end{equation}
For $X$ on three vertices the two available columns leave at
least four and two requirements respectively. On six vertices
they leave at least seven and five. Both bounds follow immediately
after including the cost of a hit. For $Y$ on five vertices the
last column can leave as few as three requirements. The only such
term is $X_{j-1}$ on three vertices, just bounded.
All applications with a bounded number of extra letters lie within
the range of \cref{lem:bound} for large $n$.

In \eqref{eq:Y} for $S=ab$ only two hits can leave zero
requirements. Both orders give the same result. Hence
\begin{equation}\label{eq:first}
 Y_j^c(ab)=t^c_{ab}b_{j-1}+\orderr2.
\end{equation}
Also $Y_j^c(a)=\orderr2$. Here the terms with no hit contain
$X_{j-1}$ on three vertices or $Y_{j-1}^c$ on three vertices.
Use \eqref{eq:improved} for the first and \eqref{eq:bound} for the
second. In \eqref{eq:X} for $X_j(ab)$, removing $a$, the only
term left to consider after \eqref{eq:first} is
\[
 b_{j-2}\sum_{y\notin\{a,b\},\,c}t^c_{ay}t^c_{by}=\orderr2
\]
by \eqref{eq:overlap}, summing the bound $O(n^{-3})$ over $M$
colours. In detail the no-hit terms here are
\[
 \sum_{y\notin\{a,b\},\,c}t^c_{ay}
       (Y_{j-1}^c(by)-Y_{j-1}^c(aby)).
\]
The term on three vertices has four requirements and the hit terms
have mass $O(1/n)$ with at least one requirement. Thus
$X_j(ab)=\orderr2$ as well.
Substitution at a single requirement gives
\begin{equation}\label{eq:single}
 Y_j^c(\varnothing)=-S_C b_{j-2}+\orderr2,\qquad
 X_j(a)=-S_V b_{j-2}+\orderr2 .
\end{equation}
Indeed, for the first identity sum
$t^c_{uv}(X_{j-1}(uv)-Y_{j-1}^c(uv))/2$.
For the second, sum $t^c_{ay}(Y_{j-1}^c(y)-Y_{j-1}^c(ay))$.
All these identities hold also at $j=0$ by the initial conditions.

\subsection{Four vertices}
For a four-element set $S$, write $\sum_{ab|uv}$ for the three
partitions of $S$ into pairs. We claim
\begin{align}
 Y_j^c(S)&=-2 b_{j-2}\sum_{ab|uv}t^c_{ab}t^c_{uv}+\orderr3,
       \label{eq:fourY}\\
 X_j(S)&=- b_{j-2}\sum_{ab|uv}K_{ab,uv}+\orderr3 .
       \label{eq:fourX}
\end{align}
In \eqref{eq:Y}, no hit leaves at least six requirements, with
$X$ on six vertices covered by \eqref{eq:improved}. One hit
leaves at least four, at a cost $O(1/n)$. On hitting $a,b$ the
only term needed is $-Y_{j-1}^c(uv)$, as $X$ on two or three
vertices is $\orderr2$. Either pair may be hit first, giving
\eqref{eq:fourY} by \eqref{eq:first}.

In \eqref{eq:X} remove $a$. Hitting $b$ again leaves
$-Y_{j-1}^c(uv)$ as the only term to retain. Summing in $c$ gives
the corresponding $K$ term. With no hit the difference involves
$Y_{j-1}^c(S+y)$, bounded in \eqref{eq:improved}, and
$Y_{j-1}^c((S-a)+y)$. Apply \eqref{eq:fourY} to the latter. For
each choice of $b$ in $S-a$, with $u,v$ the two remaining vertices,
\[
 \sum_c |t^c_{uv}|\sum_{y\notin S}|t^c_{ay}t^c_{by}|=O(n^{-4})
\]
by \eqref{eq:overlap}. This proves \eqref{eq:fourX}.

\subsection{A pair and a colour}
For distinct $a,b$ put
\[
 \Delta^c_{ab}=\sum_{u,v}t^c_{uv}K_{au,bv},\qquad
 A_* = 4S_V+3S_C-\frac1{2n}.
\]
We now refine \eqref{eq:first} to
\begin{equation}\label{eq:pair}
 Y_j^c(ab)= t^c_{ab}b_{j-1}-4(t^c_{ab})^2 b_{j-2}
       +(A_* t^c_{ab}-\Delta^c_{ab})b_{j-3}+\orderr3 .
\end{equation}
For $j\ge1$ abbreviate $f=X_{j-1}-Y_{j-1}^c$.
Split \eqref{eq:Y} according to the number of vertices hit.

\emph{Two.} The contribution is
\[
 t^c_{ab}\big(f(\varnothing)-2f(a)-2f(b)+4f(ab)\big).
\]
Using \eqref{eq:first} and \eqref{eq:single} gives the first two
terms of \eqref{eq:pair} and $(4S_V+S_C)t^c_{ab}b_{j-3}$ up to
$\orderr3$.

\emph{One.} The contribution from hitting just $a$ is
\[
 -\sum_{u\notin\{a,b\}}t^c_{au}\big(f(bu)-2f(abu)\big).
\]
Only the main term of $Y_{j-1}^c(bu)$ in \eqref{eq:first} needs
attention, and it gives $\orderr3$ by \eqref{eq:overlap}. The same
holds for $b$.

\emph{None.} Insert \eqref{eq:fourY} and \eqref{eq:fourX} into
$\frac12\sum_{u,v\notin\{a,b\}}t^c_{uv}f(abuv)$, omitting $u=v$.
In the resulting products we may extend to all $u,v$ at cost
$\orderr3$, since the added absolute mass is $O(1/n)$ and the
products and $K$ are $O(n^{-2})$. The two crossed products of
three $t$'s are negligible, since
\[
 \sum_{u,v}|t^c_{uv} t^c_{au}t^c_{bv}|
 \le n^{-1}(2/n)^2 .
\]
The parallel product gives $2S_Ct^c_{ab}$ as coefficient of
$b_{j-3}$. The two crossed $K$ terms give $-\Delta^c_{ab}$ by
interchanging $u,v$. Finally the parallel term gives
\[
 -\frac12\sum_{u,v} t^c_{uv} K_{ab,uv}=-\frac1{2n}t^c_{ab}.
\]
Indeed each colour occurs on exactly $n$ ordered pairs and
$\sum_{u,v}t^c_{uv}=0$. This proves \eqref{eq:pair}, including
$j=0$ by inspection.

\begin{proof}[Proof of \cref{prop:local}]
Use \eqref{eq:pair} in \eqref{eq:base}. Since the total absolute
mass there is at most $n$, the accumulated error is $\orderr2$.
Directly from \eqref{eq:t} and \eqref{eq:norms},
\[
 \frac12\sum_{a,b,c}(t^c_{ab})^2=\frac12-\frac1n,\qquad
 2\sum_{a,b,c}(t^c_{ab})^3=
 \frac{2(M-1)(M-2)}{n^2M}=\frac2n+O(n^{-2}),
\]
and $A_*=5/n+O(n^{-2})$. The remaining coefficient is
\begin{equation}\label{eq:cycle}
 \frac12\sum_{a\ne b,\,c}t^c_{ab}\Delta^c_{ab}
 =\frac12\sum_{a,b,u,v}K_{ab,uv}K_{au,bv}
 =\frac{4Q}{n^4}+O(n^{-2}).
\end{equation}
In the product in \eqref{eq:K} require $a\ne b$, $u\ne v$,
$a\ne u$, $b\ne v$. The simultaneous equalities
\[
 \chi(a,b)=\chi(u,v),\qquad \chi(a,u)=\chi(b,v)
\]
have $8Q+nM$ solutions. For four distinct vertices we traverse
the cycle $a,b,v,u$ in eight ways. If vertices coincide, properness
forces $a=v$ and $b=u$, giving the other $nM$ solutions. With
just one equality imposed there are at most $n^3$ choices and
the extra coefficient is $-1/M$. With neither imposed it is
$1/M^2$ on at most $n^4$ choices. This proves \eqref{eq:cycle}
and gives \eqref{eq:local}.
\end{proof}

\section{Evaluation of the sum}\label{sec:evaluation}

\begin{proof}[Proof of \cref{thm:main}]
Let $B(u)=\sum_{j=0}^L b_j u^j$ and write
\[
 P(u)=u+2u^2+(-5/2+4\gamma)u^3,\qquad
 G(u)=u^2/2+2u^3/3+(-5/8+\gamma)u^4 .
\]
Thus $G'=P$. By \cref{prop:local}, uniformly for $0\le u\le1$,
\begin{equation}\label{eq:ode}
 B'=(-u/2+P/n) B+E,\qquad |E|+|E'|=O(n^{-2}).
\end{equation}
Indeed, in degrees $j<L$ the coefficient of $E$ has absolute value
at most $Cq^j/n^2$ for an absolute constant $C$. The remaining
degrees $L$ through $L+3$ contribute $O((1+L)q^{L-3})$ even
after one derivative, by \cref{lem:bound}.

To see the first correction directly, differentiate
\[
 e^{(u^2-1)/4}\left(1+\frac{G(1)-G(u)}n\right)B(u).
\]
The terms linear in $1/n$ cancel. The derivative is
\[
 e^{(u^2-1)/4}\left[
 \left(1+\frac{G(1)-G(u)}n\right)E(u)
 +\frac{G(1)-G(u)}{n^2}P(u) B(u)\right]=O(n^{-2})
\]
since $G,P,B$ and the exponential are bounded.
As $B(0)=1$ and $G(1)=13/24+\gamma$, integration gives
\begin{equation}\label{eq:B1}
 B(1)=e^{-1/4}\left(1+\frac{13/24+\gamma}{n}\right)+O(n^{-2}).
\end{equation}
Evaluating \eqref{eq:ode} and its derivative at one now gives
\[
 B'(1)=-\tfrac12e^{-1/4}+O(n^{-1}),\qquad
 B''(1)=-\tfrac14e^{-1/4}+O(n^{-1}).
\]

It remains to put back $D_j$. For $j\le L$ each denominator in
\eqref{eq:D} is at least $3/4$, so $1\le D_j\le2^j$. The exact identity
\[
 D_{i+1}-D_i=D_{i+1}
 \left(\frac{3i+1}{n}-\frac{2i^2}{n(n-1)}\right)
\]
first gives $D_j-1=O(j^2 2^j/n)$. Substituting this bound for
$D_{i+1}-1$ in the same identity and summing yields
\[
 D_j=1+\frac{3j^2-j}{2n}
       +O\left(\frac{j^3 2^j}{n^2}\right),
\]
since $\sum_{i<j}(i+1)^3 2^{i+1}\le 2 j^3 2^j$.
By \cref{lem:bound} the remainder is summable against $|b_j|$.
Consequently \cref{prop:circle} and \eqref{eq:B1} give
\begin{align*}
 \Rnorm &= B(1)+\frac{3B''(1)+2B'(1)}{2n}+O(n^{-2})\\
 &= e^{-1/4}\left(1+\frac{13/24+\gamma-7/8}{n}\right)+O(n^{-2}),
\end{align*}
as required.
\end{proof}

For the equivalent alone, \eqref{eq:first} in \eqref{eq:base} gives
$(j+1)b_{j+1}=-b_{j-1}/2+\orderr1$. The argument above with the
factor $e^{(u^2-1)/4}$ and the bound on $D_j-1$ already gives
$\Rnorm=e^{-1/4}+O(n^{-1})$.

\section{A formula to any fixed order}\label{sec:orders}

Write $E=u\,\mathrm d/\mathrm du$ and define
\begin{equation}\label{eq:formal}
 w_s=[u^s]\log\left(\sum_{j=0}^m b_j u^j\right),\qquad
 P_r(j)=[t^r]\prod_{i=0}^{j-1}
 \frac{1-t}{(1-(2i+1)t)(1-(i+1)t)} .
\end{equation}
The logarithm is formal. In particular $w_s$ uses only packings
of size at most $s$. Each $P_r$ is a polynomial of degree at most
$2r$, as proved below. Thus the formula will require only finitely
many differentiations, independent of $n$.

\begin{theorem}\label{thm:all}
For every fixed integer $h\ge0$, uniformly over one-factorizations,
\begin{equation}\label{eq:all}
 \Rnorm=\left.\sum_{r=0}^h n^{-r} P_r(E)
      \exp\left(\sum_{s=2}^{4h+2} w_s u^s\right)\right|_{u=1}
      +O_h(n^{-h-1}).
\end{equation}
For $2\le s\le4h+2$ one has $w_s=O_h(n^{-\lceil(s-2)/4\rceil})$.
\end{theorem}

Here the $w_s$ are evaluated on the given factorization and can
depend on $n$. For example, at $h=1$ the first terms are
\[
 \begin{aligned}
 w_2&=-\tfrac14+\tfrac1{2n},&
 w_3&=\tfrac2{3n}+O(n^{-2}),\\
 w_4&=(-5/8+\gamma)/n+O(n^{-2}),&
 w_5,w_6&=O(n^{-2}).
 \end{aligned}
\]
Indeed $w_2=b_2$. For the rest, divide the formal relation
\eqref{eq:local} through degree five by $\sum_j b_j u^j$.
The inverse series has bounded coefficients through that degree by
\cref{lem:bound} and $b_0=1$, so the errors stay $O(n^{-2})$.
Integrating the resulting logarithmic derivative gives the display.
Together with $P_1(j)=(3j^2-j)/2$ this explains how
\eqref{eq:all} recovers \eqref{eq:main}.

One may also read $w_s$ as a sum over connected configurations.
Let $I(e,f)$ indicate that two triples have a vertex or a colour in
common, so $I(e,e)=1$. With $\tau(e)$ the weight in \eqref{eq:t},
\[
 w_s=\frac1{s!}\sum_{e_1,\ldots,e_s}
 \left(\prod_i\tau(e_i)\right)
 \sum_{G\ \mathrm{connected\ on}\ [s]}(-1)^{|E(G)|}
       \prod_{ij\in E(G)}I(e_i,e_j).
\]
Here triples may repeat, each with an unordered vertex pair, and
$G$ is simple. Indeed expanding $\prod_{i<j}(1-I(e_i,e_j))$
gives all graphs. For a fixed graph the unrestricted sum factors
over components. Grouping by their vertex partition and using
the exponential formula proves the identity.

\begin{proof}[Proof of \cref{thm:all}]
Use \cref{lem:bound} with $H=\max(3,h+2)$ and take
$d\ge\max(16,4/\alpha)$ fixed accordingly. Again put
$L=\lfloor n/d\rfloor$ and $B(u)=\sum_{j=0}^L b_j u^j$.

\emph{First returns.}
Collect all sums with a positive number of requirements into a
vector $Z_j$. Order the vertices once and for all, and in
\eqref{eq:X} remove the first required vertex. The recurrences
\eqref{eq:Y}--\eqref{eq:base} have the form
\[
 Z_{j+1}=T Z_j+v b_j,\qquad (j+1)b_{j+1}=\lambda Z_j.
\]
The column $v$ gives precisely the steps returning to zero
requirements. Its only possible nonzero entries are $t^c_{ab}$
at $Y^c(ab)$. Since $Z_0=0$ we may use the first recurrence also
at negative $j$, with zero extension. For $D=4h+1$ this gives
\begin{equation}\label{eq:paths}
 (j+1)b_{j+1}
 =\sum_{s=2}^{D+1}a_s b_{j+1-s}+\lambda T^D Z_{j-D},
 \qquad a_s=\lambda T^{s-2}v .
\end{equation}
Taking $j=s-1\le D$ eliminates the remainder. Since $b_1=0$,
comparison with the formal logarithmic derivative in
\eqref{eq:formal} gives $a_s=s w_s$.

After the initial row $\lambda$, every path starts with three
requirements. After $t\le D$ further steps, of which $r$ are hits
in the sense of \cref{lem:bound}, the number remaining is at least
$3+t-4r$ and at most $3+2D$. Even a step hitting two vertices
counts as one hit. The total absolute weight of paths with these
parameters is at most
\[
 n\binom tr4^{t-r}\left(\frac{40(3+2D)}n\right)^r .
\]
This follows by the row sum bounds in the proof of
\cref{lem:bound}. A return at $t=s-1$ requires
$r\ge\lceil(s+2)/4\rceil$, giving the asserted bound on $w_s$.

In the last term of \eqref{eq:paths} the final number $k$ is positive
and $k\ge4(h+1-r)$. Thus $r+g(k)\ge h+2$. Indeed for $r\le h$ use
$\lceil4x/3\rceil\ge x+1$ at $x=h+1-r$, and for $r>h$ use $g(k)\ge1$.
Applying \eqref{eq:bound} to each endpoint now gives, for $0\le j\le L$,
\[
 |\lambda T^D Z_{j-D}|=O_h(q^j n^{-h-1}).
\]
The initial range condition $2j+3\le\alpha n$ holds for large $n$
and is preserved at every step.

\emph{The exponential.}
Set $G(u)=\sum_{s=2}^{D+1}w_s u^s$. The bounds on $w_s$ give
uniform bounds on $G$ and its derivatives on $[0,1]$.
By \eqref{eq:paths}, $B'-G'B$ and its first $2h$ derivatives
are $O_h(n^{-h-1})$. For degrees below $L$ use
$\sum_j(1+j)^{2h}q^j<\infty$, and for degrees $L$ through $L+D$
use $O_h((1+L)^{2h}q^{L-D})$. Integrating $(e^{-G}B)'$ and then
using the equation successively for the derivatives of $B-e^G$
gives
\[
 \sup_{0\le u\le1}|(B-e^G)^{(i)}(u)|=O_h(n^{-h-1})
 \qquad(0\le i\le2h).
\]

\emph{The remaining factors.}
Denote the product in \eqref{eq:formal} by $D_j(t)$, so that
$D_j(1/n)=D_j$. Its logarithm has coefficient
\[
 [t^\ell]\log D_j(t)=
 \frac1\ell\left(\sum_{i<j}\big((2i+1)^\ell+(i+1)^\ell\big)-j\right)
 \qquad(\ell\ge1).
\]
This is a polynomial of degree at most $\ell+1$. Exponentiation
gives $\deg P_r\le2r$.

For a uniform remainder, expand the two factors for each $i$ as
\[
 \sum_{\ell\ge0}(2i+1)^\ell t^\ell,\qquad
 1+\sum_{\ell\ge1}i(i+1)^{\ell-1}t^\ell.
\]
All coefficients are nonnegative. Increasing one exponent by one
multiplies its coefficient by at most $2i+1$ or $i+1$, respectively,
in the sense of an inequality also when the coefficient vanishes.
Every term of degree $r+1$ is obtained at least once this way. Thus
\[
 P_{r+1}(j)\le S_j P_r(j),\qquad S_j=\sum_{i<j}(3i+2)=(3j^2+j)/2.
\]
Apply this inequality $h+1$ times to each term of the tail. For
$j\le L$ the series converge at $1/n$, so
\[
 0\le D_j-\sum_{r=0}^h n^{-r} P_r(j)
        \le (S_j/n)^{h+1}D_j .
\]
This argument works even for $S_j\ge n$. Since $D_j\le2^j$
and $|b_j|\le B_0 q^j$ with $B_0$ depending only on $h$, the
summed error is $O_h(n^{-h-1})$. Finally $Eu^j=ju^j$, so we may
apply $P_r(E)$ to $B$ and evaluate at one. Replacing $B$ by $e^G$
costs $O_h(n^{-h-1})$ by the derivative bounds above.
Together with \eqref{eq:tail} this proves \eqref{eq:all}.
\end{proof}

\appendix
\section{A bound for a Gaussian integral}\label{sec:contour}

We give the deformation argument of \cite{Steiner,arrays} in the
special case used here.
Taking absolute values in the original integral would lose an
exponential factor. The idea is to move only the conjugate variables.
The price for moving them is controlled by a trace bound.

\begin{lemma}\label[lemma]{lem:deform}
Fix $0<\delta<1$ and $D\ge1$. Let $N=4m$, and let $U,J_*$ be
homogeneous polynomials on $\C^N$ of degrees $4,N$ respectively.
Suppose
\[
 |U(y)|\le((1-\delta)\norm y)^4,\qquad
 |J_*(y)|\le\norm y^N .
\]
Let $\mathcal M$ be a complex linear map to square matrices satisfying
\eqref{eq:slices} with $B_i=\mathcal M(e_i)$. Suppose also that
\[
 |U(y)-U(y')|\le D\norm{\mathcal M(y-y')}_{\op} R^3
 \quad\text{for }\norm y,\norm{y'}\le R .
\]
Then, for $N$ sufficiently large in terms of $\delta,D$,
\[
 \left|\int_{\C^N} U(y)^m\ov{J_*(y)}
       e^{-\norm y^2}\frac{\dd y}{\pi^N N!}\right|\le1.
\]
\end{lemma}

\begin{proof}
\emph{The choice of contour.}
For parameters $a>0$, $0<\sigma<1$ to be specified, put
\[
 f(v)=\tfrac14\tr((\mathcal M(v)^*\mathcal M(v))^2),\qquad
 v=\arg\min_h\left(\tfrac12\norm{y-h}^2+a f(h)\right),
 \quad p=y-v,\quad w=p+\sigma^2y.
\]
For $A=\mathcal M(v)$ and $B=\mathcal M(h)$ the second real
derivative of $f$ in direction $h$ is
\[
 \tfrac12\norm{A^*B+B^*A}_{\HS}^2+\norm{BA^*}_{\HS}^2
 \le 2\norm{A^*B}_{\HS}^2+\norm{BA^*}_{\HS}^2 .
\]
Summing over the directions $e_i,\ii e_i$ and using
\eqref{eq:slices} gives $\tr_\R\nabla^2 f(v)\le6\norm v^2$.
Also $f$ is convex. The strictly convex coercive objective has a
unique minimum. The equation $v+a\nabla f(v)=y$ makes $v$ smooth
and, with $H=a\nabla^2 f(v)$,
\[
 0\le Dp=I-(I+H)^{-1}\le I,\qquad Dp\le H .
\]
By Euler's identity $\Re\ip{v}{p}=4af(v)\ge0$. In particular
\begin{equation}\label{eq:prox}
 \norm v,\norm p\le\norm y,\qquad
 a\norm{\mathcal M(v)}_{\op}^4\le4af(v)\le\norm y^2,\qquad
 \Re\ip y w\ge\norm p^2+\sigma^2\norm y^2 .
\end{equation}

\emph{The integral identity.}
Replace $\ov y$ by $\ov w$ in the conjugate polynomial and the
exponent, with the factor $\det(\partial_{\ov y}\ov w)$.
To justify this set $W=(1-t)\ov y+t\ov w$ and $A_0=\partial_{\ov y}W$,
the matrix of Wirtinger derivatives
$(\partial W_i/\partial\ov y_j)_{ij}$.
Let $K_j$ be the determinant of $A_0$ with column $j$ replaced by
$\partial_t W$. For the entire function
\[
 V(y,W)=U(y)^m\ov{J_*(\ov W)}\exp(-\textstyle\sum_i y_i W_i)
\]
we have
\[
 \partial_t(V(y,W)\det A_0)=
       \sum_j\partial_{\ov y_j}(V(y,W)K_j).
\]
The derivatives on $V$ agree by $A_0 K=(\det A_0)\partial_t W$.
Differentiating the replaced column gives the derivative of the
determinant on the left. The other terms cancel in pairs by
commutation of mixed partials. For $0\le t\le1$ the exponential
has modulus at most $e^{-\sigma^2\norm y^2}$ by \eqref{eq:prox}.
All other factors and their required derivatives grow polynomially
for fixed $N$. Indeed $Dv=(I+H)^{-1}$ has norm at most one and
the third derivatives of $f$ are linear, giving
$\norm{D^2v}=O_{a,N}(\norm y)$. Integration by parts in real
coordinates and integration in $t$ prove the identity.

For $I_0$ multiplication by $\ii$, the complex linear part
$C=(Dp+I_0^{-1}Dp I_0)/2$ is Hermitian positive semidefinite,
with $\tr_\C C=\tr_\R(Dp)/2\le3a\norm y^2$.
Thus $\partial_{\ov y}\ov w=\sigma^2 I+\ov C$. Factoring out
$\sigma^2$ and using $1+t\le e^t$ on the eigenvalues gives
\begin{equation}\label{eq:jacobian}
 |\det(\partial_{\ov y}\ov w)|\le
       \sigma^{2N}\exp(6a\norm y^2/\sigma^2).
\end{equation}

\emph{The bound.}
Set $\rho=\delta/100$, choose $0<\eta<1$ with
$27e\eta/\rho\le\delta/2$, and put
\[
 \sigma=\eta^4/(2D),\qquad a=\rho\sigma^6/6,\qquad
 R_*=\sqrt N+\norm p+\sigma\norm y .
\]
Then $\norm w\le R_*$ and $\norm{w-p}\le\sigma R_*$.
By \eqref{eq:prox}, if $a\sigma^{22}N\ge1$ then
$\norm{\mathcal M(v)}_{\op}\le\sigma^5R_*$, since
$a\norm{\mathcal M(v)}_{\op}^4\le R_*^2/\sigma^2$.
Apply the variation bound from $y$ to $p$ with $R=R_*/\sigma$,
and from $p$ to $w$ with $R=R_*$. In the second step use
$\norm{\mathcal M(w-p)}_{\op}\le\norm{w-p}$. We get
\[
 |U(y)-U(w)|\le 2D\sigma R_*^4=(\eta R_*)^4 .
\]
By the binomial theorem and $4m=N$,
\begin{align*}
 |U(y)^m\ov{J_*(w)}|
 &\le [((1-\delta)\norm w+\eta R_*)\norm w]^N\\
 &\le [(1-\delta)\norm p^2+3\eta R_*^2]^N ,
\end{align*}
using $\norm w^2-\norm p^2\le2\sigma R_*^2$.

By \eqref{eq:prox} and \eqref{eq:jacobian}, the Jacobian and
Gaussian together are bounded in modulus by
\[
 \sigma^{2N}e^{-\norm p^2-\rho\sigma^2\norm y^2}
                   e^{-(1-3\rho)\sigma^2\norm y^2}.
\]
For $u=\norm p/\sqrt N$, $b=\sigma\norm y/\sqrt N$ we have
\[
 u^2 e^{1-u^2-\rho b^2}\le1,\qquad
 (1+u+b)^2e^{1-u^2-\rho b^2}\le9e/\rho
\]
by bounding the three squares separately. The first exponential
and the polynomial factor therefore cost at most
$(N/e)^N(1-\delta+27e\eta/\rho)^N\le N!(1-\delta/2)^N$.
The remaining Gaussian with prefactor $(\sigma^2/\pi)^N$
integrates to $(1-3\rho)^{-N}$. Since $3\rho<\delta/2$ this
proves the lemma.
\end{proof}

\section{Comparison with the bipartite problem}\label{sec:comparison}

We explain the relation to the proposed asymptotic in
\cite[formula (2)]{Ar}. The calculation here is conditional.
We have not verified the proposed proof, and no part of the preceding
argument relies on it.

\begin{proposition}\label[proposition]{prop:conditional}
If the relative formula of \cite{Ar} holds for every sequence of
boards satisfying its hypotheses with one extra label per cell,
then $\Rnorm=e^{-1/4}+o(1)$ uniformly in $\chi$.
\end{proposition}

\begin{proof}
Take a uniform $m$-subset of $V$ and regard the edges across the
cut as a board of side $m$, with their colours as extra labels.
Let $N$ count rainbow permutations and $r_c$ count cells of colour $c$.
Each perfect matching crosses $2^m$ such ordered cuts, so
\[
 \E N=2^m R/\binom{2m}m,\qquad
 \Rnorm=\E N/L_m,\quad L_m=m!(M)_m/M^m .
\]
Call a board good if $\max_c r_c\le0.9m$. On good boards the
constant matrix $1/m$ witnesses strict feasibility with slack $0.1$,
and properness gives linearity. Uniformity on this class follows from
the proposed formula for every sequence.

We can generate the cut using independent uniform signs $\epsilon_x$
conditioned on having sum zero, an event of probability
$\asymp m^{-1/2}$. Before conditioning, each $r_c$ is binomial
with parameters $m,1/2$. By the exponential bound
$\Prob(r_c-m/2>t)\le\exp(-2t^2/m)$, the chance of a bad board
after conditioning is $O(m^{3/2}e^{-0.32m})$.
The bound follows by applying Markov's inequality to the exponential
of the centred sum and using $\cosh x\le e^{x^2/2}$.
Since $N\le m!$ and $\log(m!/L_m)=(1-\log 2)m+O(1)$,
bad boards contribute $o(1)$ to the ratio.

\emph{Typical cuts.}
Write $b=1-m/M$, $\delta_c=r_c/m-m/M$ and let $B_0$ be the
$2m$ by $M$ incidence matrix between vertices and colours across
the cut, divided by $m$. Let $D$ be the matrix of the same size
with every entry $1/(2m)$. In probability, uniformly over $\chi$,
\begin{equation}\label{eq:typical}
 \norm\delta_\infty=o(1),\qquad \norm\delta_2^2=\tfrac12+o(1),
 \qquad \norm{B_0-D}_{\op}=o(1).
\end{equation}
The first estimate follows from the same binomial bound. For the
second let $X_c=m-2r_c=\sum_{xy\ \mathrm{of\ colour}\ c}\epsilon_x\epsilon_y$.
In $\sum_c X_c^2-Mm$ there are $O(m^3)$ monomials on four distinct
vertices, each with multiplicity at most six. Their orthogonality
before conditioning gives second moment $O(m^3)$, hence
$O(m^{7/2})=o(m^4)$ after conditioning. Divide by $4m^2$ in
the original sum. Recentering from $1/2$ to $m/M$ subtracts
$M(m/M-1/2)^2=O(1/m)$ because $\sum_c r_c=m^2$.

For a vertex $y$, let $L_y(x,c)$ indicate $x\ne y$ and
$\chi(x,y)=c$. Each $L_y$ is a partial permutation matrix. Put
$Z=\sum_y\epsilon_y L_y$. Then
$B_0-D=-\operatorname{diag}(\epsilon)Z/(2m)$. Before conditioning,
$\E\norm Z_{\op}^4\le\E\tr((ZZ^\top)^2)=O(m^3)$, since only
$O(m^2)$ even index patterns contribute and each trace is at most
$2m$ in modulus. After conditioning and dividing by $(2m)^4$ the
fourth moment is $O(m^{-1/2})$. This proves \eqref{eq:typical}.

\emph{The proposed formula and its size on good boards.}
Use coordinates $z$ indexed by the two sets of axes and by the
colours. For a cell $e=(i,j)$ of colour $c$ put
$p_e=\exp(z_i+z_j+z_c)$, $s_c=\exp z_c$. On the orthogonal
complement of $g=(\bOne_m,-\bOne_m,0)/\sqrt{2m}$ minimize
\[
 \Psi(z)=\sum_e p_e+\sum_c(s_c-1)-\sum_a z_a ,
\]
where $a$ runs over all coordinates. At the minimum $z^*$ the row
and column sums of $p_e$ equal one, and $\sum_{e\in c}p_e+s_c=1$.
Indeed $\Psi$ is constant along $g$. Let $H^*$ be the full Hessian
there, $\Gamma=\det(H^*+gg^\top)$ and $S_2=\sum_e(p_e^*)^2$.
As $\Psi(z^*)=-\sum_a z_a^*$, the prediction of \cite{Ar} is
\begin{equation}\label{eq:prediction}
 N=(1+o(1))F_m,\qquad
 F_m=\frac{m!}{m^m}\exp(-m+\Psi(z^*))\sqrt{2/\Gamma}\,e^{-S_2/2}.
\end{equation}

We justify the minimum and the uniform bounds needed to average
this expression. For $t_c=1-r_c/m\ge0.1$ the potential differs
by a constant from
\[
 \sum_e I(1/m,p_e)+\sum_c I(t_c,s_c),
 \qquad I(x,y)=x\log(x/y)-x+y\ge0.
\]
Sublevel sets bound all the logarithms for fixed $m$, hence all
row plus column coordinates and then all coordinates on $g^\perp$.
The Hessian is positive definite there, since a null vector has
zero colour coordinates and all row plus column sums zero.
This proves existence and uniqueness on $g^\perp$.

Let $z^0$ have axis coordinates $-\tfrac12\log(mb)$ and colour
coordinates $\log b$, so $p_e^0=1/m$. The displayed cost at $z^0$
is $O(m)$, and hence so is the minimum. As $s_c^*\le1$ and
$\sum_e p_e^*=m$, nonnegativity gives
\[
 \sum_c|\log s_c^*|=O(m),\qquad
 -O(1)\le m^{-2}\sum_e\log(mp_e^*)\le0 .
\]
Write $a_i=z_i^*+\tfrac12\log m$ for each axis.
These have equal means on the two sides. Averaging
$\log(mp_e^*)=a_i+a_j+\log s_c^*$ over cells bounds these means
in absolute value, using $r_c\le m$. In any row or column the
colours are distinct, so the average of $\log s_c^*$ is bounded
below, whereas the average of $\log(mp_e^*)$ is at most zero.
Thus all $a_i$ are bounded above. The axis sums and $s_c^*\le1$
then bound them below. Finally $1-s_c^*\le C_0 s_c^*$ for an
absolute $C_0$ by summing $p_e^*$ over colour $c$. We obtain
\begin{equation}\label{eq:scale}
 p_e^*\asymp 1/m,\qquad s_c^*\asymp1 .
\end{equation}

Where these bounds hold, the Hessian on $g^\perp$ is bounded
above and below by positive multiples of the identity. Its
quadratic form on $(x,y,h)\perp g$ is comparable to
\[
 m^{-1}\sum_{ij}(x_i+y_j+h_{\chi(i,j)})^2+\norm h_2^2.
\]
Since $r_c\le m$, this controls
$m^{-1}\sum_{ij}(x_i+y_j)^2\ge\norm x_2^2+\norm y_2^2$
using $\sum_i x_i=\sum_j y_j$. The upper bound follows directly.

Let $P=(p_{ij}^*)$, let $B$ be the vertex-colour incidence
matrix with each incidence weighted by $p_e^*$, and let $g_A$
denote the restriction of $g$ to the axes. The colour block
of $H^*$ is the identity. Its Schur complement gives
\[
 \Gamma=\det(I+K),\qquad
 K=\begin{pmatrix}0&P\\P^\top&0\end{pmatrix}
       +g_Ag_A^\top-BB^\top.
\]
The lower bound for $H^*+gg^\top$ passes to $I+K$ by minimization
over the colour coordinates. Since $\norm P_{\HS}^2=S_2=O(1)$ and
$\norm B_{\HS}^2=2S_2$, we have $\norm K_{\HS}=O(1)$ and
$\tr K=1-2S_2$. Expanding the logarithm on the spectrum gives
$\log\Gamma=\tr K+O(\norm K_{\HS}^2)=O(1)$. Now
\[
 \Psi(z^*)\le\Psi(z^0)=m\log m-(M-m)\log b,\qquad
 L_m=m!e^{-m}b^{-(M-m)}b^{-1/2}(1+O(m^{-1}))
\]
by direct substitution and Stirling's formula, respectively.
Thus $F_m/L_m=O(1)$ on every good board.

\emph{The typical prediction.}
Along a sequence satisfying \eqref{eq:typical} let
$z^1=z^0-(0,0,\delta)$. The axis part of $\nabla\Psi(z^1)$ is
$B_0(e^{-\delta}-\bOne)$, and each colour entry is
$(1+\delta_c)e^{-\delta_c}-1$. Since $D\delta=0$ and
$\norm{\delta^2}_2\le\norm\delta_\infty\norm\delta_2=o(1)$,
this gradient has norm $o(1)$. Bounds \eqref{eq:scale} hold along
the segment from $z^1$ to $z^*$ by geometric interpolation.
The Hessian bounds imply $\norm{z^*-z^1}=o(1)$ and
$\Psi(z^*)=\Psi(z^1)+o(1)$. Also
\[
 \Psi(z^1)-\Psi(z^0)
  =\sum_c\big((1+\delta_c)(e^{-\delta_c}-1)+\delta_c\big)
  =-\tfrac12\norm\delta_2^2+o(1)=-\tfrac14+o(1).
\]
In particular $mp_e^*=1+o(1)$ uniformly, so $S_2=1+o(1)$.
Replacing $P$ by the constant matrix of entries $1/m$ and $B$ by
$B_0$ costs $o(1)$ in Hilbert--Schmidt norm. Hence
$\norm{B-D}_{\op}=o(1)$ and
\[
 \norm{BB^\top-DD^\top}_{\HS}
 \le(\norm B_{\HS}+\norm D_{\HS})\norm{B-D}_{\op}=o(1).
\]
For $w=\bOne_{2m}/\sqrt{2m}$ the constant off-diagonal blocks
together with $g_Ag_A^\top$ give $ww^\top$, while
$DD^\top=(M/(2m))ww^\top$. Thus $\norm K_{\HS}=o(1)$ and
$\log\Gamma=1-2S_2+o(1)=-1+o(1)$. In \eqref{eq:prediction}
the factor $\sqrt{2/\Gamma}\,e^{-S_2/2}$ tends to $\sqrt2$, as
does $b^{-1/2}$ in $L_m$.

Setting the prediction to zero on bad boards, we have proved
$F_m/L_m\to e^{-1/4}$ in probability. The uniform bound gives
the same limit in expectation. Applying the proposed relative
estimate on good boards and the initial bound on the others
proves the conditional assertion.
\end{proof}

\section*{Formal verification}

The accompanying development in Lean 4.36.0 with Mathlib 4.36.0
proves \cref{thm:main,thm:all}. In the namespace \texttt{RainbowMatchings},
\texttt{leading} gives the uniform limit $e^{-1/4}$, and
\texttt{corrected} gives \eqref{eq:main} with absolute error at most
$C/n^2$ in $\Rnorm$.

The definition \texttt{Factorization} completes $\chi$ to
a symmetric table on $n$ symbols. Every row is a permutation, with
the same extra symbol on the diagonal. Conversely, in any such
table each other symbol occurs exactly once off the diagonal in
each row and therefore gives a perfect matching.
The function \texttt{rainbowCount} counts sets of $m$ triples, each
consisting of two vertices in increasing order and their assigned colour.
The pairs are disjoint and the colours distinct.
The function \texttt{cycles} counts ordered traversals
on four distinct vertices with both pairs of opposite edges equal
in colour, divided by eight. The function \texttt{reference} is $\bench$.

The theorem \texttt{all\_orders} gives a single family of polynomials
satisfying \eqref{eq:formal} and $\deg P_r\le2r$. For each $h\ge0$
it gives both the bounds on $w_s$ and the error bound in \eqref{eq:all},
with constants and threshold chosen before $n$ and the factorization.
The proof uses a finite roots-of-unity filter for the tail.
It estimates the Euler derivatives at one by testing the recurrences
against shifted powers. For the product it clears the two denominators
at each step and bounds the error of the truncated recurrence.

The examples following \cref{thm:all}, the connected-graph
interpretation of $w_s$, the comparison of the two schedules and
the conditional result in \cref{prop:conditional} are outside these
formal statements. The proof of \cref{thm:main} is independent of
the example at $h=1$.
\newpage

\section*{Use of artificial intelligence}
The author directed the project and selected the question and results.
Astra 6.3, used through Codex, developed the original arguments. Astra 6.3
also developed the final proofs, wrote the Lean formalization and the
manuscript, and checked references. Separate sessions of the same model were
used for mathematical review and for the audit of the formal statements.
Claude Opus 5.6 (Anthropic) was used for a further literature search, a last
check of the formal statements and small edits of the text.
No human expert has reviewed
the proofs.

\end{document}